\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage[margin=29mm]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{inkblue}{HTML}{234D78}
\definecolor{copper}{HTML}{B9512A}
\usepackage[colorlinks=true,citecolor=inkblue,linkcolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={New primes in translated elliptic sequences},pdfsubject={Number theory; arithmetic geometry}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{construction}{Construction}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\BB}{\mathfrak{B}}
\newcommand{\FF}{\mathfrak{F}}
\newcommand{\pp}{{\mathfrak{p}}}
\newcommand{\qq}{{\mathfrak{q}}}
\newcommand{\aaid}{\mathfrak{a}}
\newcommand{\discE}{\mathfrak{D}_E}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\hh}{\widehat{h}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\coeff}{\operatorname{size}}
\allowdisplaybreaks[2]
\title{New primes in translated elliptic sequences}
\author{Yaroslav}
\date{\today}

\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vspace{1.2em}
    {\large\@author\par}
    \vspace{0.6em}
    {\normalsize\@date\par}
  \end{center}\vspace{1em}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
Let $P$ have infinite order on an elliptic curve over a number field, and suppose $nP+Q\ne O$ for $n\ge1$. Under the truncated Vojta inequality, we answer a 2004 question of Everest and Shparlinski: every sufficiently late square-root denominator of $x(nP+Q)$ has a new prime of multiplicity one. The cutoff is uniform at bounded relative height over a fixed field. We compute the leading logarithmic weight in both ranks. Under three further hypotheses, a trace criterion counts the successful indices in any block.
\end{abstract}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=0.36cm,y=0.36cm,>=Stealth,font=\small]
  \fill[inkblue!9] (0,0)--(-2,3)--(3,5)--(5,2)--cycle;
  \foreach \i in {-7,...,9}{\foreach \j in {-2,...,7}{
    \fill[black!23] (\i,\j) circle (0.53pt);
  }}
  \draw[->,black!42] (-7.5,0)--(9.65,0) node[right,black] {$a$};
  \draw[->,black!42] (0,-2.65)--(0,7.7) node[above,black] {$b$};
  \draw[inkblue,dashed] (-2,3)--(3,5)--(5,2);
  \draw[inkblue,very thick,->] (0,0)--(-2,3) node[above left] {$(-2,3)$};
  \draw[copper,very thick,->] (0,0)--(5,2) node[below right] {$(5,2)$};
  \foreach \i/\j in {-5/-2,7/-1,0/0,-7/1,3/5,-4/6,8/7}{\fill[inkblue] (\i,\j) circle (1.8pt);}
  \node[below left] at (0,0) {$0$};
  \draw[->,thick,inkblue] (11.1,2.7)--(18,2.7) node[midway,above=4pt] {$a\bar P+b\bar Q$};
  \begin{scope}[shift={(8.856cm,0.972cm)}]
    \draw[inkblue!55] (0,0) circle (1.53cm);
    \foreach \j in {0,...,18}{\fill[inkblue] ({90-360*\j/19}:1.53cm) circle (1.65pt);}
    \foreach \j in {7,12}{\fill[copper] ({90-360*\j/19}:1.53cm) circle (2.6pt);}
    \node[above] at (90:1.62cm) {$O$};
    \node[above right] at ({90-360/19}:1.53cm) {$\bar P$};
    \node[right,copper] at ({90-360*7/19}:1.60cm) {$\bar Q$};
    \node[left,copper] at ({90-360*12/19}:1.60cm) {$-\bar Q$};
    \node at (0,0) {$m=19$};
  \end{scope}
\end{tikzpicture}
\caption{A return after nineteen steps. With $\bar Q=7\bar P$ and $\ord(\bar P)=19$, the indices $12$ and $31$ hit the same target. The shaded cell is a fundamental domain of the kernel.}
\label{fig:return}
\end{figure}

\section{The first return}

A prime remembers an elliptic sequence by a single clock. If $nP+Q$ reduces to the origin, then it does so again exactly one order of $\bar P$ later. To find a new prime at $n$, we must show that the short clocks cannot account for the entire denominator.

Figure~\ref{fig:return} occurs on $y^2=x^3+2x+2$ over $\F_{17}$. Take $\bar P=(5,1)$ and $\bar Q=(0,6)$. Doubling gives $2\bar P=(6,3)$, $4\bar P=(3,1)$, $8\bar P=(13,7)$ and $16\bar P=(10,11)=-3\bar P$; also $7\bar P=\bar Q$. Two short relations, $(-2,3)$ and $(5,2)$, encode the long one: $(31,1)=-3(-2,3)+5(5,2)$.

Everest and Shparlinski posed the general expectation in 2004~\cite{ES}. Even when $Q=O$, uniformity in the curve is a separate question~\cite{EMW,IS}: a bound for the number of exceptions need not bound the last one. For translates, see especially Verzobio~\cite{VZ} on dependence by endomorphisms. Our argument for independent points uses a common-prime estimate in the spirit of Silverman~\cite{Sil}; the point is to apply it to a reduced basis, not to two long multiples.

\subsection{Statement}

Fix a number field $K$ of degree $d$ and a finite set $S$ of finite places containing those above $2$. Let $E/K$ be an elliptic curve, $P,Q\in E(K)$, with $P$ of infinite order and $Z_n=[n]P+Q\ne O$ for every $n\ge1$. Write $H=\hh(P)$, $h_n=\hh(Z_n)$, with the canonical height normalized by $\hh(R)=\tfrac12 h(x(R))+O_E(1)$ as in~\cite{AEC}. Here $h$ is the absolute logarithmic Weil height and $\log$ is natural; bit counts use $\log_2$.

Use the good places $\pp\notin S$ of $E$, denoted collectively by $G$. In a locally minimal equation put
\[
 b_\pp(R)=\tfrac12\max\{0,-v_\pp(x(R))\},\qquad
 \omega_\pp=\frac{\log\Nm\pp}{d},\qquad
 \BB_n=\prod_{\pp\in G}\pp^{b_\pp(Z_n)}.
\]
Here $v_\pp$ is the integral valuation, with $v_\pp(0)=+\infty$. The local parameter $-x/y$ at $O$ shows that $b_\pp(R)$ is an integer, positive exactly when $\bar R=O$. These depths are independent of the locally minimal equation. Thus $\BB_n$ is the square-root denominator on $G$, with no global minimal model required. Define
\begin{equation}\label{eq:fresh}
 \FF_n=\prod_{\substack{\pp\in G,\ b_\pp(Z_n)=1\\ b_\pp(Z_j)=0\ (1\le j<n)}}\pp,
 \qquad f_n=\frac{\log\Nm\FF_n}{d}.
\end{equation}
Call an index successful if $\FF_n\ne(1)$. Multiplicity one is in the square-root denominator: in the denominator of $x$ itself it is multiplicity two. In particular, success implies the original primitive-divisor assertion.

\begin{theorem}[New-prime law]\label{thm:main}
Assume the truncated Vojta inequality stated in Section~\ref{sec:heights}. Fix $B\ge0$ and impose $\hh(Q)\le BH$. Uniformly in $E,P,Q$ as $n\to\infty$,
\begin{equation}\label{eq:law}
 f_n=(c_n+o_{K,S,B}(1))h_n,\qquad
 \frac{1}{\zeta(2)}\le c_n\le 1
\end{equation}
for all sufficiently large $n$. If $P,Q$ are independent modulo torsion over $\Z$, then $c_n=1$. In this case, for every fixed $T>0$, requiring also $\ord(\bar P)>Tn$ gives the same asymptotic, with the error now allowed to depend on $T$.

Otherwise write $[b]Q-[a]P=W$ with $b>0$, $(a,b)=1$ and $W$ torsion of order $r$ (order one for $O$). Put $u=bn+a$, positive for large $n$. Then
\begin{equation}\label{eq:coefficient}
 c_n=\sum_{\substack{t\mid u,\ (t,r)=1\\ nt\le ru}}
 \frac{1}{t^2}\prod_{\substack{\ell\mid u/t\\ \ell\nmid r}}(1-\ell^{-2}),
\end{equation}
where products indexed by $\ell$ are over rational primes.
\end{theorem}

\begin{corollary}\label{cor:es}
Under the same inequality, every fixed sequence in the question of Everest and Shparlinski has a primitive prime ideal divisor at every sufficiently large index. For $Q=O$ the last exceptional index for good places is bounded in terms of $K,S$ alone, and
\[
 f_n=\left(\prod_{\ell\mid n}(1-\ell^{-2})+o_{K,S}(1)\right)n^2\hh(P).
\]
\end{corollary}

\begin{proof}
For fixed data take $B=\hh(Q)/H$. Since $\sqrt{h_n}\ge n\sqrt H-\sqrt{\hh(Q)}$, \eqref{eq:law} forces $f_n>0$ for large $n$. In any given integral equation enlarge $S$ by the primes dividing its discriminant. Elsewhere the equation is minimal, so the new primes in \eqref{eq:fresh} are new in the original sequence. When $Q=O$ one has $b=r=1$, $a=0$, so only $t=1$ occurs. The local minimal formulation needs no enlargement depending on a chosen equation.
\end{proof}

The lower constant in \eqref{eq:law} is sharp: use $Q=O$ and take $n$ through products of the first several primes. The relative-height condition also matters. For $P=2R$, $Q=-(2N-1)R$ with $R$ of infinite order, no positive index gives $O$, yet $Z_{N-1}=-R$ and $Z_N=R$. There can be no unrestricted uniform cutoff in the shift.

Section~\ref{sec:trace} gives a second description of the conclusion for a whole block. It tests all divisors between the new simple part and the full good denominator. Its small-prime, logarithmic and approximation assertions use respectively the extended Riemann hypothesis, Schanuel's conjecture and a finite-place tensor comparison. Corollary~\ref{cor:joint} combines all four hypotheses. None of the three extra hypotheses is needed for \eqref{eq:law}.

\section{Two heights on the Legendre family}\label{sec:heights}

Here is the precise Diophantine hypothesis. We use the bounded-degree truncated Vojta inequality~\cite{Voj} on smooth projective varieties $X$ over fixed number fields. For a reduced simple normal crossings divisor $D$ (possibly empty), an ample height $h_A$, fixed degree bound and $\epsilon>0$, outside a proper closed set and the boundary,
\begin{equation}\label{eq:vojta}
 h_{K_X+D}(x)\le N_D^{(1)}(x)+\log\rd(K(x))+\epsilon h_A(x)+O(1).
\end{equation}
Here $K(x)$ denotes the field of the point over the chosen base, $\rd(L)=|\operatorname{disc} L|^{1/[L:\Q]}$, and the normalized counting function counts each non-excluded prime of contact once, even at a crossing. We need no uniformity in the variety in \eqref{eq:vojta}. In particular we do not apply it separately with an unspecified constant on every varying curve.

Put $\discE$ equal to the minimal discriminant ideal and set
\[
 H_E=1+h(j_E)+d^{-1}\log\Nm\discE.
\]
For $R,R'\ne O$ define
\[
 \begin{aligned}
 A_E(R)&=\sum_{\pp\in G,\ \bar R=O}\omega_\pp,&
 M_E(R)&=\sum_{\pp\in G}b_\pp(R)\omega_\pp,\\
 g_E(R,R')&=\sum_{\pp\in G,\ \bar R=\bar R'=O}\omega_\pp.
 \end{aligned}
\]
The two sums on the first line differ only in the treatment of repeated prime factors. The second line counts the overlap of two supports.

\subsection{A bounded change of field}

Complete the square and write $y^2=\prod_{i=1}^3(x-e_i)$. Over $L=K(e_1,e_2,e_3,\sqrt{e_2-e_1})$, of relative degree at most twelve, we obtain
\begin{equation}\label{eq:legendre}
 Y^2=t(t-1)(t-\lambda),\qquad
 t=\frac{x-e_1}{e_2-e_1},\qquad \lambda=\frac{e_3-e_1}{e_2-e_1}.
\end{equation}
At a good prime away from $2$, work first in a minimal equation. Its three roots are distinct modulo the prime and all differences are units. Passage to the chosen equation multiplies differences by a square in the local field. Consequently $L/K$ is unramified there, $\lambda,1-\lambda$ are units, and the change to the Legendre coordinate in the minimal equation is by a unit scaling and integral translation. It preserves both reduction to the origin and the depth $b_\pp$.

For every fixed auxiliary field $L_0$ we have
\begin{equation}\label{eq:disc}
 \log\rd(LL_0)\ll_{K,L_0}H_E,\qquad
 h(\lambda)\ll 1+h(j_E).
\end{equation}
Indeed, away from fixed primes and primes below bad reduction there is no ramification. In bounded degree the discriminant exponent at a tame rational prime is bounded by the degree, and there are bounded exponents at the finitely many possible wild primes by the local different bound. The sum of the logarithms of the remaining ramified rational primes is at most $\log\Nm\discE$ up to a fixed constant. Root discriminants do not increase on passage to subfields. The second assertion follows from the degree-six rational map $j=256(1-\lambda+\lambda^2)^3/(\lambda^2(1-\lambda)^2)$.

Write $t_R$ for the coordinate of $R$. We will use
\begin{equation}\label{eq:t}
 M_E(R)\le \tfrac12 h(t_R)=\hh(R)+O(1+h(\lambda)).
\end{equation}
The inequality follows place by place from the depth observation, summing over all extensions of each prime. For the equality, the duplication map on $t$ is
\[
 t\longmapsto \frac{(t^2-\lambda)^2}{4t(t-1)(t-\lambda)}.
\]
Its numerator and denominator, homogenized to degree four, have no common zero. Evaluation gives the upper height bound and the resultant identities the lower one, with error $O(1+h(\lambda))$ on either side of $4h(t)$. Indeed the coefficients of the identities and the nonzero resultant are fixed polynomials in $\lambda$. Telescope after division by successive powers of four. The limiting half-height is unchanged by the fixed affine change of coordinate for each curve.

\begin{lemma}[Uniform height scale]\label{lem:scale}
Under \eqref{eq:vojta}, $H_E\ll_K\hh(R)$ for every nontorsion $R\in E(K)$.
\end{lemma}

\begin{proof}
Let $D_0=d^{-1}\log\Nm\discE$ and $D_1=d^{-1}\log\Nm\rad(\discE)$. Apply \eqref{eq:vojta} to $j=j_E$ on the line marked at $0,1728,\infty$, with $\epsilon=1/12$. At good primes not above $6$, positive valuations of $j$ and $j-1728$ are multiples of three and two respectively, by $j=c_4^3/\Delta$ and $j-1728=c_6^2/\Delta$ in a minimal equation. Hence
\[
 \tfrac{11}{12} h(j)\le D_1+\tfrac13 h(j)+\tfrac12 h(j-1728)+O_K(1).
\]
The finitely many exceptional or marked values have bounded height. Thus $h(j)\ll_K 1+D_1$.

Minimality gives $D_0\le h(j)+12D_1+O_K(1)$. In fact, if both $3v(c_4)$ and $v(\Delta)$ were at least $12+3v(48\cdot864)$, the identity $c_4^3-c_6^2=1728\Delta$ would make the short equation with coefficients $-c_4/48,-c_6/864$ integral even after scaling down by a uniformizer. This contradicts minimality. Subtract the pole order of $j$ from $v(\Delta)$ to obtain the asserted local minimum and sum over bad places.

If $D_1>0$, then $D_1\ge (\log 2)/d$. The conductor contains every bad prime, so the Szpiro quotient is bounded in terms of $K$. The Hindry--Silverman height bound~\cite{HS}, in the form $\hh(R)\gg_{K,\sigma_0}D_0$ for Szpiro quotient at most $\sigma_0$, applies. Now $H_E\ll_K D_1\le D_0$. If $D_1=0$, the heights of $j$ and $\lambda$ are bounded. For $\hh(R)\le1$, \eqref{eq:t} and Northcott's theorem give only finitely many pairs $(\lambda,t_R)$ in our bounded degree. Their positive canonical heights have a positive lower bound. This suffices also for all twists.
\end{proof}

\subsection{A uniform overlap alternative}

\begin{lemma}\label{lem:overlap}
Assume \eqref{eq:vojta}. For every $0<\eta<1$ there is $C=C(K,S,\eta)$ such that, for all $E/K$ and $R,R'\in E(K)$ different from $O$,
\begin{equation}\label{eq:one}
 (1-\eta)\hh(R)-CH_E\le A_E(R)\le M_E(R)\le\hh(R)+CH_E.
\end{equation}
Moreover, either
\begin{equation}\label{eq:two}
 g_E(R,R')\le\eta(\hh(R)+\hh(R'))+CH_E
\end{equation}
or there are an integer $1\le k\le C$ and $0\ne\phi\in\End_{\overline K}(E)$ of degree at most $C$ with $[k]R'=\phi R$.
\end{lemma}

\begin{proof}
The upper bounds are \eqref{eq:t}. We give the details of the exceptional set for the lower bound and the overlap, since here a constant depending on the fiber would change the result.

\textbf{The fixed spaces.} Let $U=\PP^1\setminus\{0,1,\infty\}$ and let $V_j$ for $j=1,2$ be the $j$-fold fiber power over $U$ of the family \eqref{eq:legendre}. Mark the sum of the $j$ coordinate zero sections, that is, the loci where a specified coordinate point is $O$. This is a simple normal crossings divisor. Take a smooth projective compactification $X_j$ on which the projection and the $t_i$ extend, and the closure $D_j$ of the marked divisor has simple normal crossings. This is obtained by closing the graph and resolving the boundary in characteristic zero, without changing $V_j$. The complement lies over $0,1,\infty$ since $V_j$ is proper over $U$.

On $V_j$ the canonical bundle is trivialized by the exterior product of $d\lambda$ with the relative invariant differentials. Twice the marked divisor equals $\sum_i t_i^*(\infty)$ there. Errors from extending these identities are vertical. The heights of such divisors off the boundary are $O(1+h(\lambda))$: dominate both signs by a multiple of the sum of the three whole fibers. It follows that
\[
 h_{K_{X_j}+D_j}=\tfrac12\sum_i h(t_i)+O(1+h(\lambda)).
\]
Any fixed ample height on $X_j$ is $O(1+h(\lambda)+\sum_i h(t_i))$ on the points in question. Indeed the inverse to the coordinate presentation on the affine locus is covered by finitely many polynomial presentations into a projective embedding, and the heights of the $Y_i$ are bounded by the equation of the family.

Apply \eqref{eq:vojta} over $K$ to points of absolute degree at most $12d$, with its ample error small enough to give coefficient $\eta$ after \eqref{eq:t}. The root discriminant costs $O_K(H_E)$ by \eqref{eq:disc}. Outside a fixed finite set, the marked model over $U$ computes contact at good primes in $G$ by reduction of the original points. This follows by spreading out the fixed model and using \eqref{eq:legendre}. Other primes cost at most $O_{K,S}(H_E)$ in the truncated count. At a prime of $K$, normalized weights of places above it sum to at most its weight when counted without ramification multiplicity. Consequently the two counting functions are bounded above, up to this error, by
\[
 A_E(R)\quad\text{and}\quad A_E(R)+A_E(R')-g_E(R,R'),
\]
respectively. The minus sign comes from counting a prime on both axes only once. Rearranging and using the upper bounds proves \eqref{eq:one} and \eqref{eq:two} away from the exceptional loci.

\textbf{Exceptional varieties.} Work component by component, extending the ground field by a fixed finite extension when necessary. The bounds on degree and root discriminant persist by \eqref{eq:disc}. On any exceptional curve dominating $U$, all coordinate heights are $O(1+h(\lambda))$ since the base map on the normalized projective curve is finite. This proves the required estimates there by increasing $C$. We defer finitely many fixed fibers to the end. It remains to consider an irreducible surface $W\subset X_2$ dominating the base.

If its generic fiber avoids $(O,O)$, then common reduction costs $O(1+h(\lambda))$ away from finitely many fibers. Indeed the intersection of the closed surface with the zero pair over $U$ lies over a finite set cut out by a nonzero polynomial $F$ in the base coordinate. After excluding finitely many primes, common reduction implies $F(\lambda)=0$ in the residue field. For $F(\lambda)\ne0$ the sum is bounded by $h(F(\lambda))+O(1)$. Here one can sum upstairs over all extensions of each good prime: outside fixed primes the field used in \eqref{eq:legendre} and its compositum with the fixed coefficient field are unramified over $K$ at these primes.

Suppose now that the generic fiber contains the zero pair. Its geometric components are conjugate, so each contains that pair. They have the same geometric genus, at least one since there is no rational curve in an abelian variety.

In genus one the image of each normalization is an elliptic subgroup: choose a point above the origin for its zero and use rigidity. After a finite base change separating the components, these subgroups spread out over a nonempty open of the base. More explicitly, take their closures, shrink to smooth proper geometrically connected fibers, and shrink again so the origin, inversion and addition preserve the closed family. The last conditions hold generically and their failure has constructible image. The closures exhaust the original fibers there by properness, after deleting any vertical components. Degrees of the projections on the resulting curves are constant after shrinking. A zero projection is excluded by $R,R'\ne O$. If the projections are isogenies $p_1,p_2$, the relation has $k=\deg p_1$ and $\phi=p_2\circ p_1^\vee$, transported back to $E$. Both required bounds follow from the two projection degrees.

In genus at least two resolve the projective surface to $Y\to W$ and write $\pi:Y\to\PP^1$ for the base map. Let $A$ be ample on $Y$. There exist fixed positive integers $a,c$ with
\[
 aK_Y-A+\pi^*\OO_{\PP^1}(c)\quad\text{linearly equivalent to an effective divisor}.
\]
In fact the restriction of $K_Y$ to each smooth geometric generic component is its canonical bundle. For large $a$, Riemann--Roch yields a nonzero section of $aK_Y-A$ on the generic fiber, by base change for sections. Its poles on the surface are vertical and can be cleared by entire fibers. Off the resulting divisor we obtain $h_A\le a h_{K_Y}+c h(\lambda)+O(1)$. Use \eqref{eq:vojta} on this fixed $Y$ with empty boundary and ample error $1/(2a)$. Over the isomorphism locus the lift adds no field degree beyond the fixed field of definition. Absorption gives $h_A\ll H_E$, so both coordinate heights are $O(H_E)$. The excluded sets, including the complement of the isomorphism locus, contribute at most curves and points on $W$, already covered or on fixed fibers.

\textbf{Fixed fibers.} For each of the finitely many remaining values of $\lambda$ in $U$, apply \eqref{eq:vojta} to the fixed Legendre curve or its square with the same markings. The canonical bundle is trivial and the same counts work. Exceptional points have bounded height. On the square, exceptional curves missing the zero pair contribute common primes only over a fixed finite set, by properness. A curve through the zero pair of geometric genus one is an elliptic subgroup as above. In higher genus apply \eqref{eq:vojta} to its smooth projective normalization with empty boundary: the canonical bundle is ample, so the height is $O(H_E)$ after absorption, apart from finitely many points. The singular points are finite as well. Taking the maximum over the fixed list proves the lemma.
\end{proof}

Let $A_E^{[1]}(R)$ count just the primes of depth one, with weights $\omega_\pp$. Every discarded prime contributes at least one extra copy to $M_E-A_E$. Thus
\begin{equation}\label{eq:simple}
 A_E^{[1]}(R)\ge 2A_E(R)-M_E(R)
 \ge(1-2\eta)\hh(R)-O_{K,S,\eta}(H_E).
\end{equation}

\section{Two short relations instead of one long one}\label{sec:lattices}

Assume $P,Q$ independent over $\Z$ modulo torsion. The triangle inequality for the canonical height norm gives
\begin{equation}\label{eq:norm}
 \left|\sqrt{h_n/H}-n\right|\le\sqrt B,\qquad
 \hh([a]P+[b]Q)\le (1+B)(a^2+b^2)H.
\end{equation}
Fix $T\ge1$. We bound the total weight of primes with $\bar Z_n=O$ and $m=\ord(\bar P)\le Tn$. For every such prime, the kernel of $(a,b)\mapsto[a]\bar P+[b]\bar Q$ is precisely
\begin{equation}\label{eq:lattice}
 \Lambda_{m,n}=\{(a,b)\in\Z^2:a-nb\equiv0\pmod m\},\qquad
 [\Z^2:\Lambda_{m,n}]=m.
\end{equation}
This lattice depends on $m,n$ but not otherwise on the prime. Every nonzero vector $v=(a,b)$ in it gives a nontorsion point $R_v=[a]P+[b]Q$ reducing to $O$ there.

\textbf{A short vector.} Fix $0<\delta<1$. If the shortest length is at most $\delta\sqrt n$, forget $m$ completely. Count all such primes using the union of the supports of $R_v$ for all the short vectors in $\Z^2$. Use Lemma~\ref{lem:scale} and the upper bounds \eqref{eq:t} and \eqref{eq:norm}, independent of $\eta$. This costs at most
\[
 \sum_{0<\|v\|\le\delta\sqrt n} A_E(R_v)
 \ll_{K,S,B} H\sum_{0<\|v\|\le\delta\sqrt n}(1+\|v\|^2)
 \ll_{K,S,B} \delta^4 n^2 H
\]
once $\delta\sqrt n\ge1$. Charging separately for each order in this case would lose the estimate.

\textbf{A short basis.} Otherwise choose a shortest vector $v$ and complete it to a basis $v,w$ of the lattice. This is possible since a shortest vector is primitive in the lattice. Subtract a multiple of $v$ so the parallel component of $w$ has length at most $\|v\|/2$. The perpendicular length is $m/\|v\|$. Since $\|v\|\le2\sqrt m$ by Minkowski's theorem,
\[
 \max(\|v\|,\|w\|)\ll_T\delta^{-1}\sqrt n.
\]
Choose one such basis per $m$. A prime of this order is in the overlap for $R_v,R_w$. Sum \eqref{eq:two} over the at most $Tn$ orders where it holds. The cost is at most
\begin{equation}\label{eq:ordinary}
 O_{B,T}(\eta\delta^{-2} n^2 H)+O_{K,S,T,\eta}(nH).
\end{equation}

\textbf{One exceptional basis controls them all.} Suppose even one remaining basis $v=(a,b)$, $w=(c,e)$ has the bounded relation $[k]R_w=\phi R_v$ from Lemma~\ref{lem:overlap}. Define endomorphisms
\[
 \alpha=[ke]-[b]\phi,\qquad \beta=[a]\phi-[kc],\qquad
 \psi=[n]\alpha+\beta.
\]
Then $\alpha Q=\beta P$. If $\alpha=0$, also $\beta=0$ since $P$ is nontorsion, contradicting $ae-bc\ne0$. Since $\alpha Z_n=\psi P$ and $Z_n$ is nontorsion, $\psi\ne0$. In a complex uniformization, the absolute value of an endomorphism scalar is the square root of its degree. The basis bound and the bounded degrees in the lemma therefore give
\[
 1\le D=\deg\psi\ll_{K,S,T,\eta,\delta}n^3.
\]
Now $[D]P=\psi^\vee\alpha Z_n$. At every good prime with $\bar Z_n=O$, this reduces to zero: pass to a field defining the maps, where homomorphisms extend over good reduction. Extending the residue field does not change the order of a rational point. Thus every relevant $m$ divides the very same $D$, even if $E$ has complex multiplication.

In particular there are at most $O_{K,S,T,\eta,\delta}(n^{1/2})$ exceptional orders, by the elementary divisor bound $\tau(D)\ll D^{1/6}$. For each, use just $A_E(R_v)\ll_{K,S,B,T,\delta} nH$. These orders cost $O_{K,S,B,T,\eta,\delta}(n^{3/2}H)$. If no exceptional basis exists the cost is zero.

Divide by $n^2H$ and take the uniform upper limit in $n$. The resulting bound is $O_{K,S,B,T}(\delta^4+\eta\delta^{-2})$, with no dependence of the implied constant on $\eta,\delta$. First send $\eta$ to zero for fixed $\delta$, then send $\delta$ to zero. This proves
\begin{equation}\label{eq:shortclocks}
 \sum_{\substack{\pp\in G,\ \bar Z_n=O\\ \ord(\bar P)\le Tn}}\omega_\pp
 =o_{K,S,B,T}(n^2H).
\end{equation}
At a hit the earlier positive indices are precisely $n-jm>0$ with $j\ge1$. A repeat is therefore equivalent to $m<n$. Apply \eqref{eq:simple}, \eqref{eq:norm}, and $H_E\ll_K H$ to get the independent case of Theorem~\ref{thm:main}. The same proof covers $0<T<1$ by using $T=1$. The $n^{3/2}$ estimate is only for the exceptional orders, not for the total error.

\section{The rank-one correction}\label{sec:rankone}

Keep $a,b,W,r,u$ as in Theorem~\ref{thm:main}. We have $|a|\le b\sqrt B$. Take integers $i,j$ with $ib+ja=1$. The point $R=[i]P+[j]Q$ satisfies $[b]R=P+[j]W$. Consequently
\begin{equation}\label{eq:rankoneheight}
 \hh(R)=H/b^2,\qquad h_n=u^2\hh(R),\qquad H_E\ll_K\hh(R).
\end{equation}
The last bound, from Lemma~\ref{lem:scale}, is what allows $b$ to vary without limit. Omit for now the primes of residue characteristic dividing $r$. They cost at most $\log r=O_K(1)$ by Merel's torsion theorem~\cite{Mer}. Reduction of $W$ has order exactly $r$ elsewhere. We write $A^*$ for $A_E$ with this omission.

At a hit, $[u]\bar P=-\bar W$. Thus $m=\ord(\bar P)$ satisfies $m/(m,u)=r$, or equivalently
\[
 m=ru/t,\qquad t\mid u,\quad (t,r)=1.
\]
We isolate these layers without assuming that $Z_n$ can be divided arbitrarily in $E(K)$.

\begin{construction}[Division inside the given group]\label{cons:divide}
For $l\mid u$ with $(l,r)=1$, let $W_l$ be the unique element of $\langle W\rangle$ with $[l]W_l=W$. Since $(b,u)=1$, choose $s,j$ with $sb+jl=1$. Put
\[
 U_l=[u/l]P+W_l,\qquad V_l=[s]U_l+[j]Z_n.
\]
Then $[l]U_l=[b]Z_n$, so $[l]V_l=Z_n$ and $[b]V_l=U_l$.
\end{construction}

We claim that $\bar V_l=O$ exactly at the hits whose $t$ is a multiple of $l$. Indeed $\bar V_l=O$ implies both $\bar Z_n=O$ and $\bar U_l=O$, so $m\mid ru/l$, equivalently $l\mid t$. Conversely if $l\mid t$, then $[r]\bar U_l=O$ and $[l]\bar U_l=O$ at the hit. Coprimality gives $\bar U_l=O$, hence $\bar V_l=O$.

Write $M_t$ for the weight of the hits in layer $t$, counted once, still omitting the primes above $r$. Ordinary divisor inversion gives
\[
 M_t=\sum_{\substack{e\mid u/t\\(e,r)=1}}\mu(e)A^*(V_{te}),\qquad
 \hh(V_{te})=\frac{h_n}{(te)^2}.
\]
Sum over $t$ with $nt\le ru$, exactly the layers with $m\ge n$. The main term in \eqref{eq:one} gives \eqref{eq:coefficient}. The total relative-height error is at most $\eta\zeta(2)^2h_n$, and the additive errors are bounded by
\[
 O_{K,S,\eta}\big(H_E\tau(u)^2\big)
 =O_{K,S,\eta}(h_n/u)
\]
by $\tau(u)\le2\sqrt u$ and \eqref{eq:rankoneheight}. Now $u\ge n-\sqrt B$ for $n>\sqrt B$. Requiring depth one costs at most $M_E(Z_n)-A_E(Z_n)\le\eta h_n+O_{K,S,\eta}(H_E)$. Restoring the omitted primes costs at most $O_K(1)$. Taking $n\to\infty$ before $\eta\to0$ proves the claimed uniform error.

Without the cut $nt\le ru$, the nonnegative coefficients in \eqref{eq:coefficient} sum to one, by $\sum_{e\mid j}\mu(e)=0$ for $j>1$. The term $t=1$ survives for large $n$: if $rb\ge2$, use $ru/n\ge rb(1-\sqrt B/n)$; if $rb=1$, then $Q=[a]P$ and the exclusion of $Z_n=O$ forces $a\ge0$. This term alone is at least $1/\zeta(2)$. This completes the proof of Theorem~\ref{thm:main}.

\subsection{What the weight says about size}

For every primitive prime in $G$, Hasse's bound gives $\Nm\pp\ge(\sqrt n-1)^2$. In the independent case, \eqref{eq:shortclocks} permits replacing $n$ by $Tn$ in this lower bound after losing $o(h_n)$ weight, for each fixed $T\ge1$. On the other side $\log\Nm\pp\le d(h_n+O_K(H_E))$ by \eqref{eq:t}. These are statements about logarithmic weight. They give neither a count asymptotic nor a polynomial upper bound for the least primitive prime.

\section{A trace criterion for a block}\label{sec:trace}

Given a block of denominators, erase any factors that are old or repeated. How many independent signs must remain visible at small primes? We will recover the exact number of successful indices, even in a block containing failures. The same integer measures the cost of a logarithmic moment tensor. Its full-rank part is a field trace. The prime range, the field interpretation and the lower bound on cost use different inputs.

\subsection{The allowed factors}

For each ideal class choose an integral representative, using the unit ideal in the trivial class. Fix $S$ large enough to contain their supports, the primes over $2$ and the ramified primes over $\Q$. Such a fixed enlargement costs at most the sum of the added $\omega_\pp$ in \eqref{eq:fresh}. Fix any indices $1\le n_1<\cdots<n_s$, $s\ge1$. Choose integral ideals and generators as follows:
\begin{equation}\label{eq:interval}
 \BB_{n_i}=\mathfrak b_i\aaid_i,\qquad (a_i)=\aaid_i\mathfrak c_i.
\end{equation}
Every prime dividing the discarded ideal $\mathfrak b_i$ must divide some $\BB_j$ with $1\le j<n_i$, or have its square dividing $\BB_{n_i}$. There is no requirement to discard all such factors. Thus $\aaid_i$ ranges exactly over the divisors of $\BB_{n_i}$ divisible by $\FF_{n_i}$. The ideal $\mathfrak c_i$ is the chosen representative of the inverse class of $\aaid_i$. Use any generator $a_i$, taking $a_i=1$ when $\aaid_i=(1)$. Put
\[
 L=1+s+\log\Nm\left(\discE\prod_{i=1}^s\BB_{n_i}\right),\qquad X=C_{K,S}4^s L^2.
\]
A test prime $\qq$ is a degree-one prime of $K$ outside $S$ and the support of the ideal inside this norm. Its residue characteristic is $p=\Nm\qq$ and $K_{\qq}=\Q_p$. It reports the signs $\sigma_i(\qq)=(a_i/\qq)$, the quadratic residue symbols. Let $\xi$ generate the roots of unity $\mu(K)$. For $\mathbf a=(a_1,\ldots,a_s)$ form the set, without repetitions,
\[
 \Gamma(\mathbf a)=\{\sigma(\qq):\qq\text{ a test prime},\ X/2<\Nm\qq<X,\ (\xi/\qq)=1\}.
\]
The last condition matters: torsion can carry a quadratic sign but disappears under the local logarithm.

\begin{lemma}[Recovery of signs]\label{lem:sign}
Assume the extended Riemann hypothesis for finite-order Hecke $L$-functions, including Dedekind zeta functions~\cite{ERH}. With $C_{K,S}$ sufficiently large, $\Gamma(\mathbf a)$ is a group of size $2^r$, where $r$ is the dimension of the span of the $a_i$ in $K^*/(\mu(K)K^{*2})$ over $\F_2$. For any set $I$ of indices giving a basis of that span, projection to $I$ identifies $\Gamma(\mathbf a)$ bijectively with $\{1,-1\}^I$.
\end{lemma}

\begin{proof}
The generator $\xi$ is not a square in $K$: a square root would itself be torsion of order $2|\mu(K)|$. Thus $\xi$ and the $a_i$ for $i\in I$ are independent in $K^*/K^{*2}$. All other signs are products of these signs, since each remaining element differs from such a product by a square, a unit square locally at the test primes. It remains to realize all $2^{r+1}$ patterns before fixing the sign of $\xi$.

Each nonempty subset $J_0$ of this independent list defines a nontrivial quadratic Hecke character $\chi_{J_0}$ by adjoining the square root of the product. Its finite conductor has log norm $O_{K,S}(L)$. Indeed the quadratic conductor is the relative discriminant. At each place remove even valuations from the radicand before bounding by the discriminant of the resulting quadratic order. The exponent is at most $2v(2)+1$ and vanishes off $S$ and the support of the $\BB_{n_i}$. This bound costs nothing for the generators' archimedean sizes. Use the trivial character for the empty subset.

Take a fixed nonnegative smooth function $w$ compactly supported in $(1/2,1)$ of integral one. The Hecke explicit formula under the stated extended Riemann hypothesis gives, with the sum over test primes,
\begin{equation}\label{eq:prime}
 \sum_{\qq}\chi_{J_0}(\qq)\log\Nm\qq\ w(\Nm\qq/X)
  =\mathbf 1_{J_0=\varnothing}X+O_{K,S,w}(\sqrt X L).
\end{equation}
For clarity, start with the primitive character of conductor $\mathfrak f$ and all prime powers weighted by the ideal von Mangoldt function. Mellin inversion of the negative logarithmic derivative of its $L$-function and a shift to real part $-1/2$ give the pole term and $-\sum_\rho X^\rho\widehat w(\rho)$ over nontrivial zeros. The remaining integral and the residue at zero are $O_{K,w}(\log(2\Nm\mathfrak f))$ by the functional equation. In this standard explicit formula~\cite{IK}, the number of zeros in a unit interval at height $t$ is $O_K(\log(2\Nm\mathfrak f)+\log(2+|t|))$. Rapid decay of $\widehat w$ and $\Re\rho=1/2$ give the error in \eqref{eq:prime}. Prime powers of exponent at least two and primes of residue degree at least two cost $O_K(\sqrt X)$ by the elementary Chebyshev bound over the rational primes. The omitted primes cost $O_{K,S}(L)$.

For prescribed signs $\epsilon_j$ expand the product of the $r+1$ factors $(1+\epsilon_j\chi_{\{j\}}(\qq))/2$. The main term is $X/2^{r+1}$ and the error remains $O_{K,S,w}(\sqrt X L)$ because the absolute coefficients sum to one. Since $r\le s$, our choice of $X$ with a large enough constant gives every pattern. After fixing the torsion sign, the remaining patterns form the graph of a homomorphism from $\{1,-1\}^I$, as asserted.
\end{proof}

\subsection{Logarithmic coordinates}

The elements indexed by $I$ are multiplicatively independent modulo torsion. Otherwise divide the exponent vector of a nonzero relation by its largest common power of two in the torsion-free quotient. Reducing modulo squares now gives a nonempty relation, a contradiction. Extend $I$ to indices $I'$ giving a basis of the rational span of all $a_i$ in $(K^*/\mu(K))\otimes_{\Z}\Q$. Write $h=|I'|$. Let $\lambda_i(z)$ be the rational linear form recording the coordinates of $a_i$ in this basis; in particular $\lambda_i(z)=z_i$ for $i\in I'$. These forms are unrelated to the Legendre parameter.

At any fixed test prime let $\theta=(\log_p a_j)_{j\in I'}$ using $K_{\qq}=\Q_p$ and the logarithm zero on torsion and on $p$. Then $\lambda_i(\theta)=\log_p a_i$ for all $i$. For each $j\in I'$ the number $(p-1)\theta_j$ is in $p\Z_p$, inside the convergence disk of the exponential since $p$ is odd. Its exponential is $a_j^{p-1}$ in the chosen embedding. An integer linear relation exponentiates to a multiplicative relation, hence vanishes coefficient by coefficient. The $p$-adic Schanuel input~\cite{Sch} gives transcendence degree at least $h$ for these arguments together with their exponentials. The latter are algebraic, so the $\theta_j$ are algebraically independent. Separately, the complex Schanuel input~\cite{Sch} applied to any logarithms of the basis elements gives the same independence. There is no assertion of joint independence across completions.

\subsection{The form and its cost}

Let $k\ge3$ and $N=2^r$. For $u\in\{0,1\}^s$, $\sigma\in\Gamma(\mathbf a)$, form the $2^s$ by $N$ matrix and its order-$k$ moment tensor
\begin{equation}\label{eq:trace}
 M(z)_{u,\sigma}=\prod_{i=1}^s(\sigma_i\lambda_i(z))^{u_i},\qquad
 \mathcal T_{\mathbf a}(z)=\sum_{\sigma\in\Gamma(\mathbf a)}M(z)_{\cdot,\sigma}^{\otimes k}.
\end{equation}
An exponent zero contributes one. Retain the rows with $u$ supported on $I$. By Lemma~\ref{lem:sign} the resulting square matrix $M_I(z)$ has entries $\sigma_I^u z_I^u$, one column per independent sign pattern. For algebraically independent basis coordinates the corresponding subtensor is the trace of a $k$-fold product, in the basis of squarefree monomials, for the field extension
\begin{equation}\label{eq:extension}
 \overline{\Q}(z_i:i\in I)\big/\overline{\Q}(z_i^2:i\in I).
\end{equation}
Here $\overline{\Q}$ denotes an algebraic closure in the chosen complex or $p$-adic algebraically closed field. Adjoining the square roots gives degree at most $N$ and the sign changes give $N$ distinct automorphisms. The $N$ monomials span and hence form a basis. For example, the cubic trace entry indexed by $u,v,w$ on $I$ is $Nz_I^{u+v+w}$ if $u+v+w$ is even in every coordinate and zero otherwise. If $r=s$ this describes the entire tensor. In general we assert this field interpretation only on the indicated rows. Frobenius signs index the embeddings; no Galois action on transcendental logarithms is inferred from Frobenius alone.

Let $\mathcal X$ be the vertices of a fixed convex $k$-gon in cyclic order, with half-perimeter $1\le\Delta\le3$. A wire of dimension $m$ between two distinct vertices carries $\sum_{j=1}^m e_j\otimes e_j$. A wire realization applies one linear map at each vertex to all its incident factors jointly. Its length is $\sum_e |e|\log_2 m_e$, with $|e|$ the Euclidean edge length. Edges need not be sides. In a tensor power the copies at each vertex are grouped.

Here is the precise approximation model. Keep the block, the choices, the bases and the test prime fixed as the tensor power $J$ grows. Set
\begin{equation}\label{eq:bits}
 P_J=2^J,\qquad Q_J=2^{J+\lceil\sqrt J\rceil},\qquad
 R_J=2^{J+2\lceil\sqrt J\rceil}.
\end{equation}
An admissible sequence, possibly along an unbounded subsequence of $J$, consists of rational Laurent polynomial tensors $V_J(z)$ in the $h$ basis variables, in the format of $\mathcal T_{\mathbf a}^{\otimes J}$, and lengths $L_J$. For a fixed constant $C$ require the following.

\textbf{Size.} Exponent vectors have $\ell^1$-norm at most $P_J$. The joint size of all coefficients is at most $Q_J J^C$. For a rational list $c$ this size is
\[
 \coeff(c)=\log_2\max(1,\max_i|c_i|)+\log_2\lcm_i\operatorname{den}(c_i),
\]
where denominators are positive and reduced.

\textbf{Finite place.} With the maximum entry norm and $|p|_p=1/p$ require
\[
 \|V_J(\theta)-\mathcal T_{\mathbf a}(\theta)^{\otimes J}\|_p\le 2^{-Q_J}.
\]

\textbf{Complex places.} On a measurable subset of at least half the volume of $\mathcal D=\{z:|z_i-1|\le1/2,\ i\in I'\}$, every $V_J(z)$ is within Frobenius error $2^{-R_J}$ of a wire realization of length at most $L_J$. The local map entries $b$ must satisfy $\log_2\max(1,|b|)\le 2^{J^C}$. The maps and networks may depend on $z$. This tests a family on a set of positive volume, not a lone numerical approximation. In dimension zero use a point of mass one.

Write $\mathcal L_{\qq}(\mathbf a)$ for the infimum of $\liminf L_J/J$ over these sequences.

\begin{theorem}[Block criterion]\label{thm:test}
Assume the Schanuel and extended Riemann hypotheses just specified and the finite-prime comparison of Section~\ref{sec:cost}. For each choice in \eqref{eq:interval} and each fixed test prime, the trace description above holds and
\[
 \mathcal L_{\qq}(\mathbf a)=\Delta\log_2|\Gamma(\mathbf a)|=r\Delta.
\]
For every admissible sequence and every fixed $A>0$, all sufficiently large admitted $J$ satisfy
\begin{equation}\label{eq:cost}
 L_J>r\Delta J-J^{-A},
\end{equation}
and there is an exact construction of length $r\Delta J+O_{s,k,\mathcal X}(\sqrt J)$. In particular the rate does not depend on the choices of bases. Minimizing over the allowed deletions and generators gives the identity
\begin{equation}\label{eq:count}
 \min_{\mathbf a}\mathcal L_{\qq}(\mathbf a)
 =\Delta\,\#\{i:1\le i\le s,\ \FF_{n_i}\ne(1)\}.
\end{equation}
\end{theorem}

The prime window here is for quadratic tests, not for divisors of $\BB_n$. The cutoff in $J$ is not asserted uniform as the block, generators, test prime or admissible sequence vary.

\section{The cost of the split trace}\label{sec:cost}

\subsection{The comparison used}

We prove Theorem~\ref{thm:test}. Assume first $r>0$. We specify the specialization of the finite-prime transfer theorem of arithmetic tensor geometry~\cite{AT} used below. Write $D(m)=\sum_{j=1}^m e_j^{\otimes k}$ on $\mathcal X$. For $X_J=D(2^{rJ})$ its spectral value is $w_J=rJ\Delta$. Fix an algebraically independent $\theta\in(\Q_p^*)^h$. Use the affine torus in the coordinates $(z_i,y_i)$ with $z_i y_i=1$ for $i\in I'$. Take $P',Q'$ with $P'$ and $Q'/P'$ growing faster than every power of $J$ and $\log_2 Q'\le J^{O(1)}$.

The comparison excludes, along any unbounded sequence of $J$, rational polynomial tensors on this chart of degree at most $P'$ and joint coefficient size at most $Q'J^{O(1)}$ which meet both of the following conditions:

\textbf{(a)} Their values at $(\theta,\theta^{-1})$ are within $2^{-Q'}$ of $X_J$ in the $p$-adic maximum norm.

\textbf{(b)} For every fixed $D>0$ and all sufficiently large $J$, on at least half of $\mathcal D$ in the $z$-coordinates, their complex values admit $Q'J^D$-bit Frobenius approximations with polynomial certificates of spectral bound $w_J-g_J$. Here $J^{-O(1)}\le g_J=o(1)$ and certificate bounds are uniform in $D$.

To see the precise scope of this invocation, both number fields of the comparison are $\Q$. Its algebraic tensor is $X_J$ itself, of size zero and with zero archimedean error. Take height allowance $P'$ and the single place $p$ of weight one; no places are discarded. The chart has base $z$, a redundant primitive element with equation $b=0$, and denominator $\prod_{i\in I'} z_i$; it has just one sheet. The genericity of the entire tuple of basis logarithms is needed here. The target has $2^{krJ}$ entries and $1\le\Delta\le3$.

A certificate is an integer polynomial tensor specialized at complex parameters. Its spectral bound must hold at every complex assignment. Total degrees and logarithms of one plus the coefficient $\ell^1$ norms of entries are $J^{O(1)}$ at most, and the positive log magnitudes of the chosen parameters are at most $2^{J^{O(1)}}$. We use only wire certificates. The planar spectral supremum $\mathcal P$ of~\cite{AT} is restriction-monotone and satisfies
\[
 \mathcal P(D(m))=\Delta\log_2 m,\qquad
 \mathcal P\left(\bigotimes_e D_e(m_e)\right)=\sum_e|e|\log_2 m_e
\]
for products of wires $D_e$ on vertex pairs $e$. Insert the local maps as variables. Each output entry has degree at most $k$ and coefficient sum at most $\prod_e m_e$. The logarithm of the latter is $O(J)$ for lengths $O(J)$ since the minimum intervertex distance is positive. For every assignment the displayed rule gives the length as an upper bound. This verifies the certificate requirement without assuming additivity on general tensors.

\subsection{Splitting without a height loss in the rate}

Let $\pi_I$ be the row projection used in \eqref{eq:trace}. Orthogonality of signs gives
\[
 (M_I(z)^{-1})_{\sigma_I,u}=N^{-1}\sigma_I^u z_I^{-u},\qquad
 U(z)=M_I(z)^{-1}\pi_I.
\]
In particular $U(z)M(z)$ is the identity on the $N$ columns. Suppose \eqref{eq:cost} fails along an unbounded subsequence for some fixed $A>0$. At each vertex apply $U(z)^{\otimes J}$ to $V_J(z)$, and call the resulting family $F_J$. This operation sends the exact moment power to $X_J$. Each nonzero matrix entry of the local map is a single Laurent monomial times $\pm N^{-J}$ of exponent norm at most $rJ$. All $k$ vertices use the same variables, so the total increase in exponent norm is at most $krJ$. Replace negative powers by positive powers of $y_i$. We get ordinary polynomials of degree at most $P'=P_J+krJ$. Each coefficient is a sum of at most $N^{kJ}$ old coefficients times $\pm N^{-kJ}$, and a common denominator grows by at most $N^{kJ}$. Thus joint size increases by at most $O_{s,k}(J)$ bits.

At the finite place the inverse costs at most $cJ$ bits, with $c=k\log_2\max(1,\|U(\theta)\|_p)$, by the ultrametric inequality. Take $Q'=Q_J-\lceil cJ\rceil$. At the complex points of $\mathcal D$ the Frobenius error is at most $2^{-R_J+O_{s,k}(J)}$, since $U(z)$ has bounded operator norm before powering. Postcomposing the local maps does not change the wires and adds only $O_{s,k}(J)$ to their log magnitude bounds. The assumed lengths are $O(J)$ on this subsequence.

Both $Q'/P'$ and $R_J/Q'$ grow faster than every power of $J$, and the new joint size is at most $Q'J^{O(1)}$. Hence the same approximations work for every fixed $D$ in (b), with uniform certificates. Conditions (a) and (b) contradict the comparison with $g_J=J^{-A}$. This proves the lower bound. We have paid linear bits in changing coordinates, not a fixed fraction of the exponential rate. The two superpolynomial precision ratios are part of the result.

\subsection{Closing the polygon}

\begin{construction}[A diagonal from a cycle]\label{cons:polygon}
Give each side a label $x_i\in\Z/M\Z$, $0\le i<k$. At the first $k-1$ vertices retain just the incident pairs satisfying $x_i-x_{i-1}=t_i$ for $1\le i<k$, with $t_i$ in a common set $A$. At the closing vertex retain $x_{k-1}-x_0=(k-1)t_k$ with $t_k\in A$. We want every surviving choice to have $t_1=\cdots=t_k$.
\end{construction}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
  \coordinate (a) at (0,2.8);
  \coordinate (b) at (-2,0);
  \coordinate (c) at (2,0);
  \draw[inkblue,thick] (a)--node[left=3pt] {$x$} (b)--node[below=3pt] {$x+t$} (c)--node[right=3pt] {$x+2t$} (a);
  \foreach \i in {a,b,c}{\fill[inkblue] (\i) circle (2.2pt);}
  \node[above] at (a) {$2t_3$};
  \node[left] at (b) {$t_1$};
  \node[right] at (c) {$t_2$};
  \node at (0,0.92) {$t_1+t_2=2t_3$};
  \draw[inkblue,->,thick] (3,1.18)--(5.1,1.18) node[midway,above=4pt] {restrict};
  \begin{scope}[shift={(7.6,0)}]
    \foreach \x/\y in {0/2.8,-1.6/0,1.6/0}{\draw[copper] (0,1.08)--(\x,\y);\fill[copper] (\x,\y) circle (2.2pt);}
    \fill[copper] (0,1.08) circle (1.6pt);
    \node[above] at (0,2.8) {$(x,t)$};
    \node[below] at (-1.6,0) {$(x,t)$};
    \node[below] at (1.6,0) {$(x,t)$};
  \end{scope}
\end{tikzpicture}
\caption{Closing a triangle makes the third difference the average of the first two. The digit sphere forces equality. Each corner can then recover the same pair $(x,t)$ from its two incident labels.}
\label{fig:cycle}
\end{figure}

Use the sphere construction of Behrend~\cite{Be} with a digit range adapted to $k$. For large $M$ take $d_0=\lfloor\sqrt{\log_2 M}\rfloor$ digits in base $b=\lfloor M^{1/d_0}\rfloor$. Allow digits from $0$ to $\lfloor(b-1)/(k-1)\rfloor$. Keep a largest class of digit vectors with the same sum of squares. There are at most $1+d_0 b^2$ classes. Thus their integers form a set $A$ of size at least
\[
 \frac{(b/(k-1))^{d_0}}{1+d_0 b^2}
 \ge M\,2^{-O_k(\sqrt{\log_2 M})}.
\]
There is neither wraparound nor a carry in $t_1+\cdots+t_{k-1}=(k-1)t_k$: both sides are less than $b^{d_0}\le M$ and all digit sums are less than $b$. In particular $t_k$ is unique from the closing difference. Its digit vector is the average of the others. Strict convexity of squared length on vectors of equal norm forces equality of all of them.

Every surviving assignment is now $x_i=x_0+it$ with $t\in A$, and conversely all such assignments survive. Each incident pair determines $(x_0,t)$. Relabel locally by this pair, sending excluded basis vectors to zero. This realizes $D(M|A|)$. Project to any $2^{rJ}$ labels, taking $\log_2 M=rJ/2+O_{s,k}(\sqrt J)$ with the positive correction large enough. The total length is $2\Delta\log_2 M=rJ\Delta+O_{s,k,\mathcal X}(\sqrt J)$.

Postcompose at each vertex with $M(z)^{\otimes J}$, where $M(z)$ denotes the matrix in \eqref{eq:trace}, not the side dimension. The resulting exact family $\mathcal T_{\mathbf a}(z)^{\otimes J}$ has degree at most $ksJ$. The entries before powering are fixed rational polynomials. Raise a common denominator to the $J$-th power and bound coefficient sums by products to see that joint size is $O_{\mathbf a,s,k}(J)$. The local log magnitudes on $\mathcal D$ are of the same order. When $r=0$ there is just one column, so the tensor is simple, no wires are needed and nonnegativity proves the lower bound. This proves the rate assertion for every choice of bases.

\subsection{Which signs cannot be erased?}

Let $J_+=\{i:\FF_{n_i}\ne(1)\}$. For any allowed deletion and $i\in J_+$, choose a prime of $\FF_{n_i}$. The valuation there is one for $a_i$ and zero for $a_j$ with $j<i$. Class representatives contribute nothing outside $S$. In any nonempty product of distinct $a_i$ from $J_+$, the prime for the largest index therefore has odd valuation. Such a product cannot be a square times a root of unity. Thus $r\ge|J_+|$ for every choice. Conversely discard everything permitted, so $\aaid_i=\FF_{n_i}$. All $a_i$ outside $J_+$ are now one and $r\le|J_+|$. This proves \eqref{eq:count} and Theorem~\ref{thm:test}.

\begin{corollary}[All late blocks]\label{cor:joint}
Assume the hypotheses of Theorems~\ref{thm:main} and~\ref{thm:test}. Fix $K,S,B$ as above. There is a single $n_0(K,S,B)$ such that for every $s\ge1$, every block with $n_1\ge n_0$, and every allowed deletion, the observed signs fill $\{1,-1\}^s$. The entire moment tensor is a trace form in the logarithmic coordinates. For each test prime the minimum asymptotic cost is $s\Delta$ per copy, in particular $3s/2$ on a unit equilateral triangle. The required test window satisfies
\[
 X\ll_{K,S,B}4^s H^2\left(\sum_{i=1}^s n_i^2\right)^2.
\]
\end{corollary}

\begin{proof}
The uniform positive lower bound in \eqref{eq:law} gives success at every index in the block. Thus \eqref{eq:count} gives minimum rate $s\Delta$. Since $r\le s$, every choice has $r=s$, so Lemma~\ref{lem:sign} gives all signs and no row projection is needed. The bound for $X$ follows from \eqref{eq:t}, Lemma~\ref{lem:scale} and $\sqrt{h_n}\le(n+\sqrt B)\sqrt H$.
\end{proof}

The arithmetic cutoff comes before the choice of the block. The approximation limit comes after fixing it and retains the two precision ratios in \eqref{eq:bits}. We do not evaluate a numerical cutoff or assert optimality of the prime window.


\begin{thebibliography}{EMW}

\bibitem[Be]{Be}
F. A. Behrend, \emph{On sets of integers which contain no three terms in arithmetical progression}, Proc. Natl. Acad. Sci. USA 32 (1946), 331--332. \href{https://doi.org/10.1073/pnas.32.12.331}{DOI}.

\bibitem[ES]{ES}
G. Everest and I. E. Shparlinski, \emph{Prime divisors of sequences associated to elliptic curves}, Glasgow Math. J. 47 (2005), 115--122. \href{https://arxiv.org/abs/math/0404129}{Preprint, 2004}.

\bibitem[EMW]{EMW}
G. Everest, G. McLaren and T. Ward, \emph{Primitive divisors of elliptic divisibility sequences}, J. Number Theory 118 (2006), 71--89. \href{https://arxiv.org/abs/math/0409540}{Preprint, 2004}.

\bibitem[HS]{HS}
M. Hindry and J. H. Silverman, \emph{The canonical height and integral points on elliptic curves}, Invent. Math. 93 (1988), 419--450. \href{https://doi.org/10.1007/BF01394340}{DOI}.

\bibitem[IS]{IS}
P. Ingram and J. H. Silverman, \emph{Uniform estimates for primitive divisors in elliptic divisibility sequences}, in Number Theory, Analysis and Geometry, Springer, 2012. \href{https://doi.org/10.1007/978-1-4614-1260-1_12}{DOI}.

\bibitem[IK]{IK}
H. Iwaniec and E. Kowalski, \emph{Analytic Number Theory}, AMS Colloquium Publications 53, 2004, Chapter 5.

\bibitem[Mer]{Mer}
L. Merel, \emph{Bounds for the torsion of elliptic curves over number fields} (in French), Invent. Math. 124 (1996), 437--449. \href{https://doi.org/10.1007/s002220050059}{DOI}.

\bibitem[AEC]{AEC}
J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, second edition, Graduate Texts in Mathematics 106, Springer, 2009.

\bibitem[Sil]{Sil}
J. H. Silverman, \emph{Generalized greatest common divisors, divisibility sequences, and Vojta's conjecture for blowups}, Monatsh. Math. 145 (2005), 333--350. \href{https://arxiv.org/abs/math/0407415}{Preprint}.

\bibitem[VZ]{VZ}
M. Verzobio, \emph{Primitive divisors of sequences associated to elliptic curves with complex multiplication}, Res. Number Theory 7 (2021). \href{https://doi.org/10.1007/s40993-021-00267-9}{DOI}.

\bibitem[Voj]{Voj}
OpenAI, \emph{Vojta's conjecture and strong Bombieri--Lang}, December 2026 preprint, bounded-degree truncated height inequality. \href{https://github.com/openai/math/tree/main/preprints}{Manuscript collection}.

\bibitem[Sch]{Sch}
OpenAI, \emph{Schanuel's conjecture} and \emph{The p-adic Schanuel conjecture}, December 2026 preprints. \href{https://github.com/openai/math/tree/main/preprints}{Manuscript collection}.

\bibitem[ERH]{ERH}
OpenAI, December 2026 preprints on the extended Riemann hypothesis. Only the critical-line assertion for Dedekind zeta functions and finite-order Hecke $L$-functions is assumed here. \href{https://github.com/openai/math/tree/main/preprints}{Manuscript collection}.

\bibitem[AT]{AT}
OpenAI, \emph{Arithmetic tensor geometry}, December 2026 preprint, in particular the planar spectral functionals and \emph{Transfer through a finite prime}. \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{Manuscript and source}.

\end{thebibliography}
\end{document}